\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\cle}{\preccurlyeq}
\newcommand{\cge}{\succcurlyeq}

\title[Independent sets of a fixed size in regular graphs]{Kahn's conjecture on independent sets of a fixed size in regular graphs}

\author{Sidhartha Mani}
\author{Pranjal Mittal}
\address{Coresource AI, Inc., San Francisco, CA, USA}
\email[S. Mani]{sid@coresource.ai}
\email[P. Mittal]{pranjal@coresource.ai}


\begin{document}

\begin{abstract}
We prove that for all integers $d\ge1$ and $r\ge0$, every $d$-regular graph on $2dr$ vertices
has at most as many independent sets of each size $k$ as the disjoint union of $r$ copies of
the complete bipartite graph $K_{d,d}$. This was conjectured by Kahn in 2001, and was known
for each $d$ when $r$ is sufficiently large, by a theorem of Davies, Jenssen and Perkins. The
graph is not assumed to be bipartite. The proof is elementary and proceeds by induction on
the number of vertices. Since the deletion of a vertex and its neighbours destroys regularity,
we prove a more general statement: for a graph with $t+m$ vertices, all degrees at most $d$
and at least $dm$ edges, the independence polynomial is bounded coefficientwise by an explicit
polynomial $P(t,m)$. When $d$ divides $m$ this polynomial is the independence polynomial of
$m/d$ copies of $K_{d,d}$ together with $t-m$ isolated vertices, and in between it
interpolates these values. The induction step is an inequality between the derivative of
$P(t,m)$ and a sum of the polynomials $P(t-1,m-u)$ over the degrees $u$ of the graph; it uses
only the convexity of $P$ in $m$ and the number of edges. The theorem has been formally
verified in the Lean 4 proof assistant.
\end{abstract}

\maketitle

\section{Introduction}

All graphs in this paper are finite, simple and undirected. An \emph{independent set} of a
graph $G$ is a set of vertices no two of which are adjacent. We write $i_k(G)$ for the number
of independent sets with exactly $k$ vertices, and
\[
I_G(x)=\sum_{k\ge0}i_k(G)\,x^k
\]
for the independence polynomial of $G$. Thus $i_0(G)=1$, and $i_1(G)$ is the number of
vertices. The total number of independent sets is $i(G)=I_G(1)$, and for $\lambda>0$ the value
$I_G(\lambda)$ is the partition function of the hard-core model on $G$ at fugacity $\lambda$.

For integers $d\ge1$ and $r\ge0$ let $rK_{d,d}$ denote the disjoint union of $r$ copies of
the complete bipartite graph $K_{d,d}$. It is $d$-regular and has $2dr$ vertices. An
independent set of $K_{d,d}$ lies in one of the two sides, so
\[
I_{K_{d,d}}(x)=2(1+x)^d-1,\qquad I_{rK_{d,d}}(x)=\bigl(2(1+x)^d-1\bigr)^r .
\]

\subsection*{Background}
Motivated by a question of Granville, Alon \cite{Alo91} conjectured that among the $d$-regular
graphs on $n$ vertices, where $2d$ divides $n$, the graph $\frac{n}{2d}K_{d,d}$ has the largest
number of independent sets; that is, $i(G)\le(2^{d+1}-1)^{n/2d}$. Kahn \cite{Kah01} proved
this for bipartite graphs by an entropy argument. Galvin and Tetali \cite{GT04} extended
Kahn's argument to the weighted count, and obtained $I_G(\lambda)\le
I_{K_{d,d}}(\lambda)^{n/2d}$ for all $\lambda\ge0$ and all $d$-regular bipartite graphs $G$ on
$n$ vertices. Zhao \cite{Zha10} removed the assumption that $G$ is bipartite. Davies, Jenssen,
Perkins and Roberts \cite{DJPR17} strengthened these results to an inequality for the
logarithmic derivative of $I_G$, and Sah, Sawhney, Stoner and Zhao \cite{SSSZ19} proved a
bound for graphs that are not regular. We refer to the survey \cite{Zha17} for an account of
this area.

All these results concern the polynomial $I_G$ at a positive real argument. In \cite{Kah01}
Kahn proposed the stronger statement for each coefficient.

\begin{conjecture}[Kahn \cite{Kah01}]
Let $d\ge1$, let $n$ be divisible by $2d$, and let $G$ be a $d$-regular graph on $n$ vertices.
Then for every $k$,
\[
i_k(G)\ \le\ i_k\bigl(\tfrac{n}{2d}K_{d,d}\bigr).
\]
\end{conjecture}

\subsection*{What was known}
For $k\le3$ the conjecture is elementary: $i_0$, $i_1$ and $i_2$ are the same for all
$d$-regular graphs on $n$ vertices, and $i_3$ is a constant minus the number of triangles.
Carroll, Galvin and Tetali \cite{CGT09} gave upper bounds for $i_k(G)$ by the entropy method,
which provide asymptotic evidence for the conjecture. Davies, Jenssen,
Perkins and Roberts \cite{DJPR18} obtained the inequality for large graphs and almost all
sizes $k$. Davies, Jenssen and Perkins \cite{DJP21} then proved the conjecture for large
graphs: for every $d$ there is a number $N(d)$ such that the inequality holds for all $k$ and
all $d$-regular graphs on $n\ge N(d)$ vertices, $2d\mid n$. Their proof uses the cluster
expansion at a fixed number of particles, and it gives no explicit value of $N(d)$. This left
the orders $n<N(d)$ open.

The same papers treat matchings in parallel. The corresponding statement for the number of
matchings with $k$ edges is the upper matching conjecture of Friedland, Krop and Markstr\"om
\cite{FKM08}, which is also proved for large $n$ in \cite{DJP21}. We do not treat matchings
here; see Section~\ref{sec:remarks}.

\subsection*{The result}
We prove Kahn's conjecture for all $d$ and all $n$.

\begin{theorem}\label{thm:main}
Let $d\ge1$ and $r\ge0$ be integers, and let $G$ be a $d$-regular graph on $2dr$ vertices.
Then for every integer $k\ge0$,
\[
i_k(G)\ \le\ i_k(rK_{d,d})=[x^k]\,\bigl(2(1+x)^d-1\bigr)^r .
\]
\end{theorem}

The graph $G$ is not assumed to be bipartite, and there is no condition on the size of $r$.
Evaluating the two polynomials at $\lambda\ge0$ we recover, for $n$ divisible by $2d$, the
inequality $I_G(\lambda)\le I_{K_{d,d}}(\lambda)^{n/2d}$ of \cite{Kah01,GT04,Zha10}.

Theorem~\ref{thm:main} is the case $t=m=dr$ of a statement about graphs that need not be
regular. For polynomials $p,q$ with rational coefficients we write $p\cle q$ if every
coefficient of $p$ is at most the corresponding coefficient of $q$. The polynomials $P(t,m)$
in the next theorem depend on $d$ and are defined in Section~\ref{sec:residual}.

\begin{theorem}\label{thm:budget}
Let $d\ge1$, $t\ge0$ and $m$ be integers with $-t\le m\le t$. Let $F$ be a graph with $t+m$
vertices, with all degrees at most $d$, and with at least $dm$ edges. Then
\[
I_F\ \cle\ P(t,m).
\]
If $m=dh$ with $h\ge0$, then $P(t,m)=(1+x)^{t-m}\bigl(2(1+x)^d-1\bigr)^h$ is the independence
polynomial of the disjoint union of $hK_{d,d}$ and $t-m$ isolated vertices, which is a graph
of this kind; in this case the bound is attained in every coefficient.
\end{theorem}

A $d$-regular graph on $n$ vertices has $dn/2\ge d\lfloor n/2\rfloor$ edges. So
Theorem~\ref{thm:budget} also gives a bound when $2d$ does not divide $n$.

\begin{corollary}\label{cor:alln}
Let $d\ge1$ and let $G$ be a $d$-regular graph on $n$ vertices. Then
\[
I_G\ \cle\ P\bigl(\lceil n/2\rceil,\lfloor n/2\rfloor\bigr).
\]
\end{corollary}

\subsection*{Method}
The starting point is the identity
\begin{equation}\label{eq:markintro}
I_F'(x)=\sum_{v\in V(F)}I_{F-N[v]}(x),
\end{equation}
where $N[v]$ consists of $v$ and its neighbours. It suggests an induction on the number of
vertices, in which one bounds each $I_{F-N[v]}$ and integrates. The graphs $F-N[v]$ are not
regular, so the induction needs a class of graphs that is closed under the deletion of closed
neighbourhoods, and a bound that depends only on a few parameters of the graph.

We use two parameters. A graph is of type $(t,m)$ if it has $t+m$ vertices, all degrees at
most $d$, and at least $dm$ edges. If $v$ has degree $u$, the deletion of $N[v]$ removes $1+u$
vertices and at most $du$ edges, since every removed edge has an end among the $u$ neighbours
of $v$. So $F-N[v]$ is of type $(t-1,m-u)$. For the union of $h$ copies of $K_{d,d}$ and some
isolated vertices we may take $m=dh$, and then every vertex has degree $0$ or $d$, so that
the deletion leads to a graph of the same form. This determines the bound $P(t,m)$ when $d$
divides $m$. For other $m$ we interpolate linearly between the two neighbouring multiples
of $d$.

By \eqref{eq:markintro}, the induction step requires
\[
\sum_{i}P(t-1,m-u_i)\ \cle\ P(t,m)'
\]
for the degrees $u_1,\dots,u_{t+m}$ of $F$. We do not compare the terms one by one. Since
$P(t-1,\cdot)$ is convex, each term is at most a combination of the values at $m$ and at
$m-d$, and the sum of the degrees, which is twice the number of edges, fixes the weights. When
$d$ divides $m$ the resulting inequality is an identity. The only choice in the proof occurs
at the upper end of the range of $m$: if $t-dh<d$, the next multiple of $d$ after $dh$ exceeds
$t$, and there is no value to interpolate to. On this last interval we still take $P(t,m)$
affine in $m$, with a slope that is defined by a differential equation
(Definition~\ref{def:slopes}) chosen so that the induction step closes.

The proof uses no entropy, no optimization over local distributions, and no asymptotic
estimate. Theorem~\ref{thm:main}, the inequality of Theorem~\ref{thm:budget} and
Corollary~\ref{cor:alln} have been formally verified in Lean 4 with Mathlib; see
Section~\ref{sec:remarks}.

\subsection*{Outline}
Section~\ref{sec:residual} contains the conventions, the identity \eqref{eq:markintro} and
the definition of $P(t,m)$. Section~\ref{sec:slopes} collects the properties of the slopes.
Section~\ref{sec:step} proves the inequality for the induction step, and
Section~\ref{sec:graphs} proves the theorems. Section~\ref{sec:remarks} contains remarks and
open problems.

\section{Conventions and the residual polynomial}\label{sec:residual}

Polynomials are in one variable $x$ and have rational coefficients. We write $[x^k]\,p$ for
the coefficient of $x^k$ in $p$, and $p\cle q$ (equivalently $q\cge p$) if $[x^k]\,p\le[x^k]\,q$
for all $k$. This order is preserved by addition, by multiplication with a polynomial
$\cge0$, and by multiplication with a nonnegative rational number. A prime denotes the
derivative with respect to $x$. Since $[x^k]\,p'=(k+1)\,[x^{k+1}]\,p$, we have the following
rule of integration:
\begin{equation}\label{eq:integrate}
\text{if } p'\cle q' \text{ and } p(0)\le q(0),\ \text{then } p\cle q .
\end{equation}

For a vertex $v$ of a graph $F$ let $N[v]$ be the set consisting of $v$ and its neighbours, and
let $F-N[v]$ be the graph obtained from $F$ by deleting these vertices.

\begin{lemma}\label{lem:mark}
For every graph $F$,
\[
I_F'=\sum_{v\in V(F)}I_{F-N[v]} .
\]
\end{lemma}

\begin{proof}
The coefficient of $x^{k}$ on the left is $(k+1)\,i_{k+1}(F)$, the number of pairs $(S,v)$ in
which $S$ is an independent set with $k+1$ vertices and $v\in S$. For a fixed vertex $v$, the
map $S\mapsto S\setminus\{v\}$ is a bijection from the independent sets of $F$ with $k+1$
vertices that contain $v$ to the independent sets of $F-N[v]$ with $k$ vertices.
\end{proof}

\subsection*{The polynomials \texorpdfstring{$A$, $B$, $J$}{A, B, J}}
Throughout the paper $d\ge1$ is a fixed integer. We put
\[
A=1+x,\qquad B=2A^d-1,\qquad J=\frac{A^d-1}{d} .
\]
Thus $B$ is the independence polynomial of $K_{d,d}$. All three polynomials are $\cge0$, and
\begin{equation}\label{eq:relations}
A^d=1+dJ,\qquad B=1+2dJ,\qquad J'=A^{d-1},\qquad B'=2dA^{d-1},\qquad J(0)=0 .
\end{equation}

\begin{definition}[Slopes]\label{def:slopes}
For integers $h\ge0$ and $v\ge1$ the polynomial $W_{h,v}$ is defined as follows.
\begin{itemize}
\item[(i)] If $v\ge d$, then $W_{h,v}=A^{v-d}B^hJ$.
\item[(ii)] If $v<d$ and $h=0$, then $W_{0,v}=(A^v-1)/v$.
\item[(iii)] If $v<d$ and $h\ge1$, then $W_{h,v}$ is the polynomial with $W_{h,v}(0)=0$ and
\[
W_{h,v}'=A^{v-1}B^{h-1}\bigl(1+2(dh+v)J\bigr).
\]
\end{itemize}
\end{definition}

In all cases $W_{h,v}(0)=0$. We never use $W_{h,0}$: in every formula below in which it could
appear, it is multiplied by zero, and such a term is to be read as $0$.

\begin{definition}[Residual polynomial]\label{def:P}
Let $t\ge0$ and $m$ be integers with $-t\le m\le t$. If $m<0$, then $P(t,m)=A^{t+m}$. If
$m\ge0$, write
\[
m=dh+s,\qquad 0\le s<d,\qquad v=t-dh,
\]
so that $v\ge s$, and put
\[
P(t,m)=A^{v}B^{h}+s\,W_{h,v}.
\]
\end{definition}

Every $P(t,m)$ has constant term $1$. For $m=dh$ we have
\begin{equation}\label{eq:grid}
P(t,dh)=A^{t-dh}B^{h},
\end{equation}
which is the independence polynomial of the disjoint union of $hK_{d,d}$ and $t-dh$ isolated
vertices. This graph has $t+dh$ vertices and $d\cdot dh$ edges. In particular $P(t,0)=A^t$ and
$P(dr,dr)=B^r$.

For fixed $t$ and $h$ with $dh\le t$, and $v=t-dh$, the definition says that $P(t,m)$ is an
affine function of $m$ on the integers of the interval $dh\le m\le\min(dh+d-1,t)$, with
increment $W_{h,v}$. If $v\ge d$, the same holds up to $m=dh+d$, because by
\eqref{eq:relations}
\begin{equation}\label{eq:rightend}
A^{v}B^{h}+d\,W_{h,v}=A^{v-d}B^{h}\,(A^d+dJ)=A^{v-d}B^{h+1}=P(t,dh+d).
\end{equation}
So $P(t,\cdot)$ interpolates linearly between consecutive multiples of $d$ as long as these do
not exceed $t$. If $v<d$, the interval $dh\le m\le t$ is the last one and has length $v<d$.
Its increment is given by (ii) or (iii) of Definition~\ref{def:slopes}.

\begin{remark}
For $d=1$ we have $B=1+2x$, $J=x$, $W_{h,v}=x(1+x)^{v-1}(1+2x)^h$ and
$P(t,m)=(1+x)^{t-m}(1+2x)^m$ for $0\le m\le t$. A graph with $t+m$ vertices, all degrees at
most $1$ and exactly $m$ edges consists of $m$ disjoint edges and $t-m$ isolated vertices, and
for such a graph Theorem~\ref{thm:budget} holds with equality.
\end{remark}

\section{The slopes}\label{sec:slopes}

\begin{lemma}[Derivatives]\label{lem:der}
Let $v\ge1$ and $w=\min(d,v)$. Then
\begin{align}
W_{0,v}'&=A^{v-1}+(v-w)\,W_{0,v-1},\label{eq:der0}\\
W_{h,v}'&=A^{v-1}B^{h-1}\bigl(1+2(dh+w)J\bigr)+(v-w)\,W_{h,v-1}\qquad(h\ge1).\label{eq:derh}
\end{align}
\end{lemma}

\begin{proof}
If $v<d$, then $w=v$ and the formulas are the definitions (ii) and (iii). Let $v\ge d$, so
$w=d$. By \eqref{eq:relations},
\[
(A^{v-d}B^{h}J)'=(v-d)A^{v-d-1}B^{h}J+2dh\,A^{v-1}B^{h-1}J+A^{v-1}B^{h}.
\]
If $v>d$, the first term is $(v-d)W_{h,v-1}$; if $v=d$, it vanishes. For $h=0$ the second
term vanishes and the third is $A^{v-1}$. For $h\ge1$ the last two terms add up to
$A^{v-1}B^{h-1}(2dhJ+B)=A^{v-1}B^{h-1}(1+2(dh+d)J)$.
\end{proof}

\begin{lemma}[Two-sided bounds]\label{lem:slopes}
For $h\ge1$ and $v\ge1$ put $L_{h,v}=A^{v}B^{h-1}J$. Then
\[
L_{h,v}\ \cle\ W_{h,v}\ \cle\ 2L_{h,v}.
\]
In particular $W_{h,v}\cge0$ for all $h\ge0$ and $v\ge1$.
\end{lemma}

\begin{proof}
Let $v\ge d$. By \eqref{eq:relations}, $B-A^d=dJ$ and $2A^d-B=1$, so
\[
W_{h,v}-L_{h,v}=A^{v-d}B^{h-1}J\,(B-A^d)=d\,A^{v-d}B^{h-1}J^2,\qquad
2L_{h,v}-W_{h,v}=A^{v-d}B^{h-1}J .
\]
Both are $\cge0$.

Let $v<d$ and put $E=A^{v-1}B^{h-1}$. Using $A^{v+d-1}=A^{v-1}(1+dJ)$ we find
\[
L_{h,v}'=E+(d+v)EJ+2d(h-1)A^{v+d-1}B^{h-2}J,
\]
where the last term is absent for $h=1$. With $W_{h,v}'=E+2(dh+v)EJ$ this gives
\begin{align*}
W_{h,v}'-L_{h,v}'&=(d+v)EJ+2d(h-1)A^{v-1}B^{h-2}J\,(B-A^d)\\
&=(d+v)EJ+2d^2(h-1)A^{v-1}B^{h-2}J^2,\\
2L_{h,v}'-W_{h,v}'&=E+2d(h-1)A^{v-1}B^{h-2}J\,(2A^d-B)\\
&=E+2d(h-1)A^{v-1}B^{h-2}J .
\end{align*}
Both are $\cge0$, and $L_{h,v}$ and $W_{h,v}$ vanish at $0$. The bounds follow from
\eqref{eq:integrate}.

Finally, $W_{0,v}\cge0$ by (i) and (ii), and $W_{h,v}\cge L_{h,v}\cge0$ for $h\ge1$.
\end{proof}

\begin{lemma}[Monotonicity and convexity]\label{lem:convex}
Let $t\ge1$ and put $\Delta_m=P(t,m)-P(t,m-1)$ for $1\le m\le t$. Then
\[
0\ \cle\ \Delta_1\ \cle\ \Delta_2\ \cle\ \dots\ \cle\ \Delta_t .
\]
Consequently, if $d\le m\le t$ and $0\le u\le d$, then
\begin{equation}\label{eq:chord}
d\,P(t,m-u)\ \cle\ (d-u)\,P(t,m)+u\,P(t,m-d).
\end{equation}
\end{lemma}

\begin{proof}
Let $1\le m\le t$, and let $h$ be the integer with $dh<m\le dh+d$. Put $v=t-dh\ge1$. By
Definition~\ref{def:P} and by \eqref{eq:rightend} we have $\Delta_m=W_{h,v}$. This is $\cge0$
by Lemma~\ref{lem:slopes}. So $\Delta_m$ is constant on $dh<m\le\min(dh+d,t)$, and it remains
to compare the increments on two consecutive intervals. For $h\ge1$ with $dh<t$, the
increment below $dh$ is $W_{h-1,v+d}=A^{v}B^{h-1}J=L_{h,v}$ by (i), and the increment above
$dh$ is $W_{h,v}$. Lemma~\ref{lem:slopes} gives $L_{h,v}\cle W_{h,v}$.

For \eqref{eq:chord}, the values $P(t,m-d),\dots,P(t,m)$ form a convex sequence in each
coefficient, and a convex sequence lies below its chord.
\end{proof}

\begin{lemma}[Tail]\label{lem:tail}
Let $a\ge1$ and $1\le j\le\min(a,d)$. Then
\[
A^{a-j}\ \cle\ A^{a}-j\,W_{0,a}.
\]
\end{lemma}

\begin{proof}
Put $c=\min(a,d)$. By (i) and (ii), $c\,W_{0,a}=A^a-A^{a-c}$. Hence
\[
W_{0,a}=\frac1c\sum_{i=1}^{c}\bigl(A^{a-i+1}-A^{a-i}\bigr)=\frac1c\sum_{i=1}^{c}x\,A^{a-i}.
\]
The polynomials $xA^{a-i}$ decrease coefficientwise as $i$ increases. So the average of the
first $j$ of them is $\cge$ the average of all $c$, that is,
$\frac1j(A^a-A^{a-j})\cge W_{0,a}$.
\end{proof}

\section{The summed extension step}\label{sec:step}

\begin{proposition}\label{prop:step}
Let $t\ge1$ and $1\le m\le t$ be integers. Let $u_1,\dots,u_{t+m}$ be integers with
\[
0\le u_i\le d,\qquad -(t-1)\le m-u_i\le t-1,\qquad \sum_{i=1}^{t+m}u_i\ \ge\ 2dm .
\]
Then
\[
\sum_{i=1}^{t+m}P(t-1,m-u_i)\ \cle\ P(t,m)'.
\]
\end{proposition}

\begin{proof}
\emph{The case $m<d$.} Here $t\ge2$: if $t=1$, then $m=1$, the second condition forces
$u_1=u_2=1$, and the third condition fails because $d>1$. Put $a=t-1\ge1$ and $w=\min(d,t)$.
We claim that for every $i$
\begin{equation}\label{eq:smallchild}
P(a,m-u_i)\ \cle\ A^{a}+(m-u_i)\,W_{0,a}.
\end{equation}
If $m-u_i\ge0$, then $m-u_i<d$ and the two sides are equal by Definition~\ref{def:P}. If
$m-u_i<0$, put $j=u_i-m$. Then $1\le j\le\min(a,d)$, the left side is $A^{a-j}$, and
\eqref{eq:smallchild} is Lemma~\ref{lem:tail}. Summing \eqref{eq:smallchild} over $i$, and
using $W_{0,a}\cge0$ and $\sum u_i\ge2dm$, we get
\[
\sum_i P(a,m-u_i)\ \cle\ (t+m)A^{a}+m\,(t+m-2d)\,W_{0,a}.
\]
On the other hand $P(t,m)=A^t+mW_{0,t}$, and by \eqref{eq:der0}
\[
P(t,m)'=tA^{a}+m\bigl(A^{a}+(t-w)W_{0,a}\bigr).
\]
The difference of the last two right sides is $m\,(2d-w-m)\,W_{0,a}$, which is $\cge0$ because
$w\le d$ and $m<d$.

\emph{The case $m\ge d$.} We first show that
\begin{equation}\label{eq:one}
\sum_{i}P(t-1,m-u_i)\ \cle\ (t-m)\,P(t-1,m)+2m\,P(t-1,m-d),
\end{equation}
where for $m=t$ the first term on the right is absent. Let $m<t$. Then $d\le m\le t-1$, and
\eqref{eq:chord}, applied with $t-1$ in place of $t$, gives
\[
d\,P(t-1,m-u_i)\ \cle\ d\,P(t-1,m)-u_i\,\bigl(P(t-1,m)-P(t-1,m-d)\bigr).
\]
The polynomial $P(t-1,m)-P(t-1,m-d)$ is $\cge0$ by Lemma~\ref{lem:convex}. Summing over the
$t+m$ indices and using $\sum u_i\ge2dm$ we obtain
\[
d\sum_i P(t-1,m-u_i)\ \cle\ d\,(t+m)\,P(t-1,m)-2dm\,\bigl(P(t-1,m)-P(t-1,m-d)\bigr),
\]
which is \eqref{eq:one} multiplied by $d$. Let $m=t$. There are $2t$ numbers $u_i\le d$ with
sum at least $2dt$, so every $u_i$ equals $d$, and both sides of \eqref{eq:one} are equal to
$2t\,P(t-1,t-d)$.

It remains to show that the right side of \eqref{eq:one} is $\cle P(t,m)'$. Write $m=dh+s$
and $v=t-dh$ as in Definition~\ref{def:P}; now $h\ge1$ and $v\ge s$.

If $v=0$, then $s=0$ and $m=t=dh$. By \eqref{eq:grid} the right side of \eqref{eq:one} is
$2dh\,P(dh-1,dh-d)=2dh\,A^{d-1}B^{h-1}$, and this is $(B^h)'=P(t,m)'$.

Let $v\ge1$, and put
\[
w=\min(d,v),\qquad E=A^{v-1}B^{h-1},\qquad T=EJ .
\]
Since $m-d=d(h-1)+s$ and $t-1-d(h-1)=v+d-1\ge d$, Definition~\ref{def:P} and (i) give
\[
P(t-1,m-d)=A^{v+d-1}B^{h-1}+s\,A^{v-1}B^{h-1}J=E+(d+s)\,T,
\]
where we used $A^d=1+dJ$. If $m<t$, then $v-1\ge s$ and
\[
P(t-1,m)=A^{v-1}B^{h}+s\,W_{h,v-1}=E+2d\,T+s\,W_{h,v-1}.
\]
By \eqref{eq:relations} and \eqref{eq:derh},
\begin{align*}
P(t,m)'&=(A^{v}B^{h})'+s\,W_{h,v}'\\
&=v\,(E+2d\,T)+2dh\,(E+d\,T)+s\bigl(E+2(dh+w)\,T+(v-w)\,W_{h,v-1}\bigr).
\end{align*}
The coefficients of the right side of \eqref{eq:one} are $t-m=v-s$ and $2m=2(dh+s)$. A direct
computation gives
\begin{equation}\label{eq:excess}
P(t,m)'-(v-s)\,P(t-1,m)-2(dh+s)\,P(t-1,m-d)=s\,(w-s)\,\bigl(2T-W_{h,v-1}\bigr).
\end{equation}
Indeed, the coefficient of $E$ on the left is $v+2dh+s-(v-s)-2(dh+s)=0$, the coefficient of
$T$ is $2dv+2d^2h+2s(dh+w)-2d(v-s)-2(dh+s)(d+s)=2s(w-s)$, and the coefficient of $W_{h,v-1}$
is $s(v-w)-s(v-s)=-s(w-s)$. For $m=t$ we have $v=s$, the term with $P(t-1,m)$ is absent, and
the same computation applies.

We have $s\le w$, since $s<d$ and $s\le v$. If $s=0$ or $s=w$, the right side of
\eqref{eq:excess} is zero; this includes the case $v=1$ and the case $m=t$. Otherwise
$1\le s<w\le v$, hence $v-1\ge1$ and $T=A^{v-1}B^{h-1}J=L_{h,v-1}$. Then
$2T-W_{h,v-1}\cge0$ by Lemma~\ref{lem:slopes}, and the right side of \eqref{eq:excess} is
$\cge0$.
\end{proof}

\begin{remark}
When $d$ divides $m$, the right side of \eqref{eq:one} is equal to $P(t,m)'$. This is the
identity of Lemma~\ref{lem:mark} for the union of $h$ copies of $K_{d,d}$ and $t-m$ isolated
vertices: $2m$ of its vertices have degree $d$, and the other $t-m$ have degree $0$.
\end{remark}

\section{Proofs of the theorems}\label{sec:graphs}

\begin{proof}[Proof of Theorem~\ref{thm:budget}]
We use induction on $t$. Let $F$ be a graph with $t+m$ vertices, degrees at most $d$ and at
least $dm$ edges, where $-t\le m\le t$.

If $m\le0$, then $P(t,m)=A^{t+m}$, the generating polynomial of all subsets of the vertex set
by size, and $I_F\cle A^{t+m}$. This includes the case $t=0$.

Let $m\ge1$, so that $t\ge1$. Let $u_1,\dots,u_{t+m}$ be the degrees of the vertices of $F$.
Their sum is twice the number of edges, so $\sum_iu_i\ge2dm$. Let $F_i$ be the graph obtained
from $F$ by deleting the $i$th vertex and its neighbours. It has $(t-1)+(m-u_i)$ vertices and
degrees at most $d$. Every edge of $F$ that is not an edge of $F_i$ has an end among the $u_i$
neighbours of the $i$th vertex; this is so also for the edges at the $i$th vertex itself.
Hence at most $du_i$ edges are deleted, and $F_i$ has at least $d(m-u_i)$ edges. Counting the
ends of the edges of $F_i$ we get
\[
2d\,(m-u_i)\ \le\ 2\,|E(F_i)|\ \le\ d\,\bigl((t-1)+(m-u_i)\bigr),
\]
so $m-u_i\le t-1$. Since the number of vertices of $F_i$ is not negative, $m-u_i\ge-(t-1)$. By
the induction hypothesis $I_{F_i}\cle P(t-1,m-u_i)$ for every $i$. By Lemma~\ref{lem:mark} and
Proposition~\ref{prop:step},
\[
I_F'=\sum_iI_{F_i}\ \cle\ \sum_iP(t-1,m-u_i)\ \cle\ P(t,m)'.
\]
Both $I_F$ and $P(t,m)$ have constant term $1$. So $I_F\cle P(t,m)$ by \eqref{eq:integrate}.

The statement about $m=dh$ is \eqref{eq:grid}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $G$ be $d$-regular on $2dr$ vertices, and take $t=m=dr$. Then $G$ has $t+m$ vertices and
$d\cdot dr=dm$ edges. Theorem~\ref{thm:budget} and \eqref{eq:grid} give
$I_G\cle P(dr,dr)=B^r=I_{rK_{d,d}}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:alln}]
Take $t=\lceil n/2\rceil$ and $m=\lfloor n/2\rfloor$. Then $t+m=n$, and $G$ has
$dn/2\ge dm$ edges.
\end{proof}

\section{Remarks and open problems}\label{sec:remarks}

\subsection*{Sharpness of Theorem~\ref{thm:budget}}
When $d$ divides $m$ the bound is attained. For other $m$ it is not sharp in general. For
example, let $0<s<d\le t$. A graph with $t+s$ vertices and at least $ds$ edges has at most
$\binom{t+s}{2}-ds$ independent sets with two vertices, whereas
$P(t,s)=A^t+\frac sdA^{t-d}(A^d-1)$ and
\[
[x^2]\,P(t,s)=\binom{t+s}{2}-ds+\frac{s(d-s)}{2}.
\]
The linear interpolation is what the induction needs; it would be interesting to know the
exact maximum of $i_k$ over the graphs of type $(t,m)$ for all $m$.

\subsection*{Orders not divisible by \texorpdfstring{$2d$}{2d}}
Corollary~\ref{cor:alln} applies to every $d$-regular graph. For $n=2t$ with $t=dh+s$ and
$0<s<d$ the bound is $A^sB^h+sW_{h,s}$, and we do not expect it to be sharp. For $d=3$ and
$n=8$ it reads
\[
I_G\ \cle\ 1+8x+16x^2+\tfrac{32}{3}x^3+\tfrac83x^4,
\]
so that $i_3(G)\le10$ and $i_4(G)\le2$, while the cube has $i_3=8$ and $i_4=2$. Which
$d$-regular graphs maximize $i_k$ when $2d$ does not divide $n$ is not known in general.

\subsection*{Equality}
Our proof does not determine the cases of equality in Theorem~\ref{thm:main}. For $k\le2$
there is equality for all $G$, and for $k=3$ exactly for the graphs without triangles. Davies,
Jenssen and Perkins \cite{DJP21} show that for $n\ge N(d)$ the inequality is strict for
$4\le k\le n/2$ unless $G$ is isomorphic to $\frac{n}{2d}K_{d,d}$. It is natural to ask
whether this holds for all $n$. A proof along the present lines would need a strict version
of Proposition~\ref{prop:step}, and of the count of deleted edges in the proof of
Theorem~\ref{thm:budget}.

\subsection*{Matchings}
Let $m_k(G)$ be the number of matchings of $G$ with $k$ edges. The upper matching conjecture
\cite{FKM08} asserts that $m_k(G)\le m_k(\frac{n}{2d}K_{d,d})$ for every $d$-regular graph $G$
on $n$ vertices, $2d\mid n$, and every $k$. It is proved for $n\ge N(d)$ in \cite{DJP21} and
remains open for smaller $n$. The matching polynomial satisfies an identity analogous to
Lemma~\ref{lem:mark}, with the deletion of the two ends of an edge in place of the deletion of
a closed neighbourhood. The deletion of the two ends of an edge of $K_{d,d}$ leaves
$K_{d-1,d-1}$, so the natural comparison graphs are unions of graphs $K_{a,a}$ with $a\le d$.
However, the direct analogue of Theorem~\ref{thm:budget} is false. Let $F$ be the graph on the
vertices $0,\dots,7$ formed by the cycle $0,1,\dots,7$ and the two chords $\{0,5\}$ and
$\{2,7\}$. Like $K_{3,3}\cup K_{1,1}$ it has $8$ vertices, $10$ edges and all degrees at most
$3$, but
\[
m_2(F)=29>27=m_2(K_{3,3}\cup K_{1,1}),\qquad m_3(F)=25>24=m_3(K_{3,3}\cup K_{1,1}).
\]
So the numbers of vertices and edges and the bound on the degrees do not suffice for
matchings, and an inductive proof of the upper matching conjecture would need further
invariants.

\subsection*{Formal verification}
Theorem~\ref{thm:main}, the inequality of Theorem~\ref{thm:budget} and
Corollary~\ref{cor:alln} have been formally verified in Lean 4 \cite{dMU21} with the library
Mathlib \cite{Mat20}. The Lean development
is available at \url{https://github.com/cosecantai/kahns-conjecture}. It follows the proof
given here: the coefficientwise order and the rule \eqref{eq:integrate}, the polynomials of
Section~\ref{sec:residual}, the lemmas of Section~\ref{sec:slopes},
Proposition~\ref{prop:step}, and the induction of Section~\ref{sec:graphs}. It also contains
the computation of the independence polynomial of $rK_{d,d}$, so that the formal statement of
Theorem~\ref{thm:main} compares the two numbers of independent sets directly. The proof
depends only on the three standard axioms of Lean and Mathlib.

\subsection*{Use of AI tools}
The proof in this paper was obtained with cosecant.ai, an AI research agent, which proposed
the proof strategy and produced the argument. The agent cosecant.ai is a product of Coresource
AI, Inc., with which the authors are affiliated. Further AI assistance was used for the Lean
formalization and in preparing the manuscript. The authors directed the research and take
full responsibility for the content of the paper.

\end{document}